\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[a4paper,left=22mm,right=22mm,top=24mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\author[]{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\opnorm}[2]{\norm{#1}_{\mathcal L(#2)}}

\title[The Daugavet property of bidual spaces]
{The Daugavet property of bidual spaces}
\date{November 2026}

\begin{document}
\begin{abstract}
We construct a separable Banach space whose bidual has the Daugavet property. The construction proceeds by successively extending finite-dimensional spaces so that prescribed vectors are approximated by averages of newly added unit vectors. A simultaneous extension argument produces finitely many fixed functionals whose norm-attaining faces approximate the unit ball of the bidual.
\end{abstract}
\maketitle

\section{Introduction}

Throughout the paper all spaces, scalars and operators are real. We say that a normed space $X$ has the \emph{Daugavet property}, shortly $X \in \mathrm{DPr}$, if
\[
\|\mathrm{Id} + T\| = 1 + \|T\|,
\]
for every rank-one operator $T \colon X \to X$. The following characterization was obtained in \cite[Lemma~2.2]{kadets}.

\begin{theorem}
Let $X$ be a normed space. The following assertions are equivalent:
\begin{enumerate}
\item $X$ has the Daugavet property.
\item For every $y \in S_X$, $x^* \in S_{X^*}$, and every $\varepsilon > 0$, there exists $x \in S_X$ such that
\[
x^*(x) \ge 1 - \varepsilon
\quad \text{and} \quad
\|x + y\| \ge 2 - \varepsilon.
\]
\item For every $\varepsilon > 0$ and every $y \in S_X$, the closed convex hull of
\[
\{\, u \in (1+\varepsilon) B_X \mid \|y + u\| \ge 2 - \varepsilon \,\}
\]
contains $S_X$.
\end{enumerate}
\end{theorem}

We give a positive answer to the question of V.~M.~Kadets and
D.~Werner recorded in \cite[Problem~2.1, p.~204]{plichko-popov},
which asks whether there exists a Banach space whose bidual
has the Daugavet property. The bidual problem is motivated in part by the fact that classical Daugavet spaces such as \(C[0,1]\) and \(L^1[0,1]\) lose the Daugavet property upon passing to their biduals.

\begin{theorem}\label{thm:main}
There exists a separable Banach space $X$ such that $X^{**}$
has the Daugavet property.
\end{theorem}

We use successive finite-dimensional extensions, as in
\cite[Sections 2--3]{hamad}. The additional ingredient is a contractive
extension into an auxiliary space $V_{C,M}$, with one prescribed
coordinate. It yields a family of functionals chosen independently of
the point of $B_X$ being decomposed.

\section{The finite-dimensional extension}\label{sec:extension}

Let $E$ be a finite-dimensional normed space, $p\in B_E$, $\delta>0$
and $n\in\N$. Put $q_n=n^{-1}(1,\ldots,1)$ and define
$F=F(E,p,\delta,n)=E\oplus\R^n$ by
\begin{equation}\label{eq:infnorm}
 \norm{(x,b)}_F=
 \inf_{t\in\R}\bigl(
   \norm{x+tp}_E+\norm{b-tq_n}_1+\delta|t|
 \bigr).
\end{equation}
This is the quotient norm induced by the surjection
\[
 Q:E\oplus_1\ell_1^n\oplus_1(\R,\delta|\cdot|)\longrightarrow F,
 \qquad Q(y,b,t)=(y-tp,b+tq_n).
\]
We identify $E$ with $E\oplus\{0\}$ and put $h_j=(0,e_j)\in F$.

\begin{lemma}\label{lem:extension}
The inclusion $E\hookrightarrow F$ is isometric, and
\begin{equation}\label{eq:meanerror}
 h_j\in B_F\quad(1\le j\le n),\qquad
 \norm{\frac1n\sum_{j=1}^n h_j-p}_F\le\delta.
\end{equation}
Under the pairing
$(f,\alpha)(x,b)=f(x)+\sum_{j=1}^n\alpha_jb_j$, one has
\begin{equation}\label{eq:dualnorm}
 \norm{(f,\alpha)}_{F^*}
 =\max\left\{
   \norm f_{E^*},\ \norm\alpha_\infty,\
   \frac1\delta\abs{\frac1n\sum_{j=1}^n\alpha_j-f(p)}
 \right\}.
\end{equation}
If $n\delta\ge2$, then
\begin{equation}\label{eq:localdaugavet}
 \norm{h_j}_F=1,\qquad
 \norm{x+h_j}_F=2\quad(x\in S_E,\ 1\le j\le n).
\end{equation}
\end{lemma}

\begin{proof}
For $x\in E$,
\[
 \norm{x+tp}_E+(1+\delta)|t|
 \ge\norm x_E+(1+\delta-\norm p_E)|t|
 \ge\norm x_E.
\]
Together with $t=0$, this proves isometry. Taking $t=0$ at $h_j$
and $t=1$ at $(-p,q_n)$ proves \eqref{eq:meanerror}.
The adjoint of the quotient map is
\[
 Q^*(f,\alpha)=
 \left(f,\alpha,\frac1n\sum_{j=1}^n\alpha_j-f(p)\right),
\]
which gives \eqref{eq:dualnorm}.
If $n\delta\ge2$, taking $f=0$ and $\alpha=e_j$ in
\eqref{eq:dualnorm} gives $\norm{h_j}_F=1$.
Finally, fix $x\in S_E$ and $j$, and choose $f\in S_{E^*}$ with
$f(x)=1$. Set $\alpha_j=1$ and $\alpha_k=f(p)$ for $k\ne j$.
Then
\[
 \abs{\frac1n\sum_{k=1}^n\alpha_k-f(p)}
 =\frac{1-f(p)}n\le\frac2n\le\delta.
\]
Thus $(f,\alpha)\in B_{F^*}$ and $(f,\alpha)(x+h_j)=2$.
The triangle inequality gives \eqref{eq:localdaugavet}.
\end{proof}

\begin{lemma}\label{lem:operator}
Let $Y$ be a normed space, $T:E\to Y$ linear and $b_1,\ldots,b_n\in Y$.
The unique linear extension $\widetilde T:F\to Y$ satisfying
$\widetilde T|_E=T$ and $\widetilde T h_j=b_j$ has norm
\begin{equation}\label{eq:operatornorm}
 \opnorm{\widetilde T}{F,Y}
 =\max\left\{
   \opnorm T{E,Y},\ \max_{1\le j\le n}\norm{b_j}_Y,\
   \frac1\delta\norm{\frac1n\sum_{j=1}^n b_j-Tp}_Y
 \right\}.
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq:dualnorm} to
$y^*\circ\widetilde T=(y^*\circ T,(y^*(b_j))_{j=1}^n)$
and take the supremum over $y^*\in B_{Y^*}$.
\end{proof}

\section{The inductive construction}\label{sec:induction}

Put $E_1=\R$ and $P_0=\varnothing$. Given $E_s$, choose a finite
$2^{-s}$-net $N_s\subset B_{E_s}$ and set
\[
 P_s=P_{s-1}\cup N_s,\qquad n_s=(s+2)!,\qquad m_s=s|P_s|.
\]
Enumerate
\[
 P_s\times\{1,\ldots,s\}
 =\{(p_{s,r},k_{s,r}):1\le r\le m_s\}.
\]
Starting with $F_{s,0}=E_s$, define
\begin{equation}\label{eq:schedule}
 F_{s,r}=F\left(F_{s,r-1},p_{s,r},\frac1{k_{s,r}},n_s\right)
 \quad(1\le r\le m_s),\qquad E_{s+1}=F_{s,m_s}.
\end{equation}
Here every $p_{s,r}$ is chosen in $E_s$ before the extensions in
\eqref{eq:schedule}. Lemma~\ref{lem:extension} gives isometric inclusions
\[
 E_s=F_{s,0}\subset F_{s,1}\subset\cdots\subset F_{s,m_s}=E_{s+1}.
\]
Let $X$ be the completion of $X_0=\bigcup_{s\ge1}E_s$, and put
$P=\bigcup_{s\ge1}P_s$. Then $X$ is separable, and
\begin{equation}\label{eq:density}
 \overline P^{\,\norm{\cdot}_X}=B_X.
\end{equation}
Indeed, $\bigcup_s B_{E_s}$ is dense in $B_X$, and
$\operatorname{dist}(x,P_s)\le2^{-s}$ for $x\in B_{E_r}$ and $s\ge r$.

For each fixed $p\in P$ and $k,M\in\N$, the construction contains
arbitrarily late elementary extensions
\begin{equation}\label{eq:recurrence}
 F(E,p,1/k,n)\qquad\text{with }M\mid n.
\end{equation}
In fact, $p\in P_s$, $k\le s$ and $M\mid(s+2)!$ for all sufficiently
large $s$. 

\section{Extensions with a prescribed coordinate}\label{sec:lifting}

Fix $C\ge1$ and $M\in\N$. On $V=V_{C,M}=\R\oplus\R^M$ put
\begin{equation}\label{eq:Vnorm}
 \norm{(a,c)}_V=
 \max\left\{
 |a|,\ \max_{1\le i\le M}|a+c_i|,\
 \max_{A\subseteq\{1,\ldots,M\}}
 \abs{a+\frac1C\sum_{i\in A}c_i}
 \right\}.
\end{equation}
Write $K=B_V$, $L(a,c)=a$, $\pi_i(a,c)=c_i$ and
$c_i^\pm=\max\{\pm c_i,0\}$. Then
\begin{equation}\label{eq:K}
 (a,c)\in K\quad\Longleftrightarrow\quad
 \begin{cases}
 |a|\le1,\quad -1-a\le c_i\le1-a &(1\le i\le M),\\
 \norm{c^+}_1\le C(1-a),\quad \norm{c^-}_1\le C(1+a).
 \end{cases}
\end{equation}
In particular,
\begin{equation}\label{eq:cbounds}
 \norm c_\infty\le2,\qquad \norm c_1\le2C
 \quad((a,c)\in K).
\end{equation}
If $(a,c)\in K$ and $|a|<1$, then
\begin{equation}\label{eq:faces}
 v_+=\left(1,-\frac{2c^-}{1+a}\right)\in K,\qquad
 v_-=\left(-1,\frac{2c^+}{1-a}\right)\in K,\qquad
 (a,c)=\frac{1+a}{2}v_++\frac{1-a}{2}v_-.
\end{equation}
All assertions follow directly from \eqref{eq:K}.

\begin{lemma}\label{lem:lifting}
Let $F=F(E,p,\delta,n)$, $f_F\in B_{F^*}$ and $0<\theta<1$.
Every contraction $T_E:E\to V_{C,M}$ with
$L\circ T_E=\theta f_F|_E$ admits a contraction $T_F:F\to V_{C,M}$
such that
\begin{equation}\label{eq:preservedbase}
 T_F|_E=T_E,\qquad L\circ T_F=\theta f_F.
\end{equation}
If, in addition,
\begin{equation}\label{eq:refreshcondition}
 M\mid n,\qquad M\ge C,\qquad \frac4C\le(1-\theta)\delta,
\end{equation}
then, for any partition $\{1,\ldots,n\}=J_1\sqcup\cdots\sqcup J_M$
with $|J_i|=n/M$, the extension may be chosen to satisfy
\begin{equation}\label{eq:saturation}
 (L+\pi_i)(T_Fh_j)=1\qquad(j\in J_i,\ 1\le i\le M).
\end{equation}
\end{lemma}

\begin{proof}
Put $a_0=\theta f_F(p)$ and $a_j=\theta f_F(h_j)$.
Since $|a_0|\le\theta<1$, apply \eqref{eq:faces} to $T_Ep$ and write
\[
 T_Ep=\frac{1+a_0}{2}v_++\frac{1-a_0}{2}v_-,\qquad
 b_j=\frac{1+a_j}{2}v_++\frac{1-a_j}{2}v_-.
\]
Then $b_j\in K$, $Lb_j=a_j$, and \eqref{eq:meanerror} gives
\begin{equation}\label{eq:regularslack}
 \norm{\frac1n\sum_{j=1}^n b_j-T_Ep}_V
 =\abs{\frac1n\sum_{j=1}^n a_j-a_0}
   \norm{\frac{v_+-v_-}{2}}_V
 \le\theta\delta.
\end{equation}
Thus $T_F|_E=T_E$, $T_Fh_j=b_j$ defines a contraction by
\eqref{eq:operatornorm}, and satisfies \eqref{eq:preservedbase}.

Assume \eqref{eq:refreshcondition}. For $(a,c)\in K$, define
\[
 R_i(a,c)=\left(a,\left(1-\frac1C\right)c+\beta_i e_i\right),
 \qquad \beta_i=1-a-\left(1-\frac1C\right)c_i\in[0,2].
\]
If $R_i(a,c)=(a,c')$, then $c'_i=1-a$, the coordinate bounds in
\eqref{eq:K} hold, and
\[
 \norm{(c')^+}_1
 \le\left(1-\frac1C\right)C(1-a)+(1-a)=C(1-a),\qquad
 \norm{(c')^-}_1\le\left(1-\frac1C\right)C(1+a).
\]
Hence $R_i(K)\subset K$.
Write $b_j=(a_j,c^{(j)})$, let $\ell(j)=i$ for $j\in J_i$, and put
\[
 \beta_i^{(j)}=1-a_j-\left(1-\frac1C\right)c_i^{(j)},
 \qquad b'_j=R_{\ell(j)}b_j.
\]
The mean change has the form
\[
 \frac1n\sum_{j=1}^n(b'_j-b_j)=(0,d),\qquad
 d=-\frac1{nC}\sum_{j=1}^n c^{(j)}
   +\frac1n\sum_{j=1}^n\beta_{\ell(j)}^{(j)}e_{\ell(j)}.
\]
Since $|J_i|=n/M$, \eqref{eq:cbounds} yields
\[
 \norm d_\infty\le\frac2C+\frac2M,\qquad
 \norm d_1\le4,\qquad
 \norm{(0,d)}_V
 \le\max\left\{\norm d_\infty,\frac{\norm d_1}{C}\right\}
 \le\frac4C.
\]
Together with \eqref{eq:regularslack}, this gives
\[
 \norm{\frac1n\sum_{j=1}^n b'_j-T_Ep}_V
 \le\theta\delta+\frac4C\le\delta.
\]
Now prescribe $T_F|_E=T_E$ and $T_Fh_j=b'_j$.
Formula~\eqref{eq:operatornorm} proves contractivity;
$Lb'_j=a_j$ and $(L+\pi_i)b'_j=1$ for $j\in J_i$ prove the rest.
\end{proof}

\section{Fixed functionals and bidual decompositions}\label{sec:fixed}

The space $X$ and its chain of finite-dimensional subspaces are now fixed.

\begin{proposition}\label{prop:fixedfaces}
Let $f\in B_{X^*}$, $0<\theta<1$, $k_0\in\N$, $\delta_0=1/k_0$,
$C\ge1$ and $M\in\N$ satisfy
\begin{equation}\label{eq:globalparams}
 M\ge C,\qquad \frac4C\le(1-\theta)\delta_0.
\end{equation}
There exist $g_1,\ldots,g_M\in X^*$ such that, with
$\phi_i=\theta f+g_i$, one has
\begin{equation}\label{eq:signbound}
 \phi_i\in S_{X^*},\qquad
 \norm{\sum_{i=1}^M\sigma_i g_i}_{X^*}\le2C
 \quad(\sigma_i\in\{-1,1\}).
\end{equation}
For these same functionals, put
$\mathcal F_i=\{z\in B_{X^{**}}:z(\phi_i)=1\}$. Then
\begin{equation}\label{eq:bidualfaces}
 B_{X^{**}}\subset
 \frac1M(\mathcal F_1+\cdots+\mathcal F_M)+\delta_0B_{X^{**}}.
\end{equation}
The functionals depend on $f,\theta,\delta_0,C,M$, but are chosen
independently of the vector in $B_{X^{**}}$ to be decomposed.
\end{proposition}

\begin{proof}
Set $V=V_{C,M}$ and $T_{E_1}x=(\theta f(x),0)$.
Along the fixed chain \eqref{eq:schedule}, apply Lemma~\ref{lem:lifting}
to each inclusion $E\subset F=F(E,p,\delta,n)$, always with
$f_F=f|_F$. Use the additional conclusion whenever
$\delta=\delta_0$ and $M\mid n$. The resulting contractions satisfy
\[
 T_F|_E=T_E,\qquad L\circ T_F=\theta f|_F.
\]
They define a contraction on $X_0$ and hence a contraction $T:X\to V$
with $L\circ T=\theta f$. Put
\[
 g_i=\pi_i\circ T,\qquad \phi_i=(L+\pi_i)\circ T.
\]
By \eqref{eq:Vnorm} and \eqref{eq:cbounds},
\[
 \norm{\phi_i}_{X^*}\le1,\qquad
 \sup_{x\in B_X}\sum_{i=1}^M|g_i(x)|\le2C,
\]
which implies the sign estimate in \eqref{eq:signbound}.

Fix $p\in P$. By \eqref{eq:recurrence}, choose an elementary extension
at $p$ with $\delta=\delta_0$ and $M\mid n$.
For its partition $J_1,\ldots,J_M$, set
\[
 z_i(p)=\frac Mn\sum_{j\in J_i}h_j\in B_X.
\]
Equations~\eqref{eq:meanerror} and \eqref{eq:saturation} give
\begin{equation}\label{eq:pfaces}
 \phi_i(z_i(p))=1,\qquad
 \norm{p-\frac1M\sum_{i=1}^M z_i(p)}_X\le\delta_0.
\end{equation}
In particular, $\norm{\phi_i}_{X^*}=1$ and each $\mathcal F_i$ is nonempty.

Identify $X$ with its canonical image in $X^{**}$.
The sets $\mathcal F_i$ are weak-star compact. Therefore
\[
 Q=\frac1M(\mathcal F_1+\cdots+\mathcal F_M)+\delta_0B_{X^{**}}
\]
is weak-star compact, being the image of a finite product of weak-star
compact sets under addition and scalar multiplication.
By \eqref{eq:pfaces} and the fact that $\phi_i$ are chosen before the selection of $p$, $P\subset Q$. Goldstine's theorem and
\eqref{eq:density} now give
\[
 B_{X^{**}}=\overline P^{\,w^*}\subset Q,
\]
as required.
\end{proof}

\section{Proof of the main theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $u\in S_{X^{**}}$ and $0<\varepsilon,\tau<1$.
Choose, in this order,
\begin{align*}
 &\eta=\frac\varepsilon8,\qquad \theta=1-\frac\varepsilon4,
 \qquad f\in S_{X^*}\text{ with }u(f)>1-\eta,\\
 &k_0\in\N\text{ with }\delta_0=\frac1{k_0}<\frac\tau2,\\
 &C\ge\max\left\{1,\frac4{(1-\theta)\delta_0}\right\},
 \qquad M\in\N,\quad
 M\ge\max\left\{C,\frac{8C}{\eta\tau}\right\}.
\end{align*}
Thus $\eta,\theta$ depend only on $\varepsilon$;
$\delta_0$ depends only on $\tau$; and $C,M$ may be chosen as
functions of $(\varepsilon,\tau)$ alone.
Apply Proposition~\ref{prop:fixedfaces} to obtain $g_i$ and $\phi_i$.
Choosing $\sigma_i$ according to the sign of $u(g_i)$ gives
\begin{equation}\label{eq:badcount}
 \sum_{i=1}^M|u(g_i)|
 =u\left(\sum_{i=1}^M\sigma_i g_i\right)\le2C.
\end{equation}
Put
\[
 I=\{i:|u(g_i)|\le\eta\},\qquad b=M-|I|.
\]
Then $b\le2C/\eta$ and $b/M\le\tau/4<1$.
For every $i\in I$,
\begin{equation}\label{eq:goodwitness}
 u(\phi_i)=\theta u(f)+u(g_i)>\theta(1-\eta)-\eta.
\end{equation}

Let $v\in B_{X^{**}}$. By \eqref{eq:bidualfaces}, there are
$z_i\in\mathcal F_i$ with
\[
 \norm{v-\frac1M\sum_{i=1}^M z_i}_{X^{**}}\le\delta_0.
\]
For $i\in I$, \eqref{eq:goodwitness} yields
\[
 \norm{u+z_i}_{X^{**}}
 \ge(u+z_i)(\phi_i)
 >1+\theta(1-\eta)-\eta
 =2-\bigl((1-\theta)+(1+\theta)\eta\bigr)
 >2-\varepsilon,
\]
since $(1-\theta)+(1+\theta)\eta
=\varepsilon/2-\varepsilon^2/32<\varepsilon$.
Consequently
\[
w=\frac{1}{\lvert I\rvert}\sum_{i\in I}z_i
\in \operatorname{conv}\left\{
z\in B_{X^{**}} : \|u+z\|\ge 2-\varepsilon
\right\}.
\]
Splitting the original average into the retained and discarded
summands, we obtain
\[
\frac1M\sum_{i=1}^M z_i
=\frac1M\sum_{i\in I}z_i+\frac1M\sum_{i\notin I}z_i
=\frac{M-b}{M}\,w+\frac1M\sum_{i\notin I}z_i.
\]
Subtracting \(w\) therefore yields
\[
\frac1M\sum_{i=1}^M z_i-w
=\frac1M\sum_{i\notin I}z_i-\frac bM\,w.
\]
There are exactly \(b\) discarded indices. Hence
\[
\begin{aligned}
\left\|\frac1M\sum_{i=1}^M z_i-w\right\|_{X^{**}}
&\le \frac1M\sum_{i\notin I}\|z_i\|_{X^{**}}
     +\frac bM\|w\|_{X^{**}}\\
&\le \frac bM+\frac bM
=\frac{2b}{M}.
\end{aligned}
\]
Combining this estimate with
\[
\left\|v-\frac1M\sum_{i=1}^M z_i\right\|_{X^{**}}\le\delta_0,
\]
we conclude that
\[
\begin{aligned}
\|v-w\|_{X^{**}}
&\le
\left\|v-\frac1M\sum_{i=1}^M z_i\right\|_{X^{**}}
+
\left\|\frac1M\sum_{i=1}^M z_i-w\right\|_{X^{**}}\\
&\le \delta_0+\frac{2b}{M}\\
&\le \delta_0+\frac{4C}{\eta M}\\
&<\tau.
\end{aligned}
\]
Here the penultimate inequality uses \(b\le 2C/\eta\), and the
last inequality follows from the choice of the parameters.
Since $v$ and $\tau$ were arbitrary,
$B_{X^{**}}=\overline{\operatorname{conv}}\left\{
z\in B_{X^{**}} : \|u+z\|\ge 2-\varepsilon
\right\}$ with respect to the norm topology in $X^{**}$.
The characterization Theorem 1.1 completes the proof.
\end{proof}

\section*{Acknowledgments}
The author used OpenAI's GPT-6 Astra to assist with mathematical exploration,
the development and checking of proofs, and the presentation of arguments. The author takes full responsibility for the mathematical content and any
remaining errors.

\end{document}